\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,etoolbox}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Mergers of sink equilibria and isolation in the replicator flow},pdfauthor={Ruixue Yuan and Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\cont}{cont}
\DeclareMathOperator{\Inv}{Inv}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathcal P}
\newcommand{\II}{\mathcal I}
\title{Mergers of sink equilibria and isolation\\ in the replicator flow}
\author{Ruixue Yuan and Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1.35em}
\begin{abstract}
Which sink equilibria of a finite game can lie in the same sink chain component of the replicator flow? We realize every partition of a finite nonempty set of sink equilibria in a game with integer payoffs and two actions per player. For each block we may independently prescribe whether its chain component is isolated. The isolated sink chain components are precisely the inclusion-minimal nonempty compact invariant sets that attract a neighborhood uniformly.

Four players mixing at a time give heteroclinic connections in both directions between adjacent sink equilibria. A separate game with~$356$ binary players uses two coupled oscillators to produce a unique sink chain component that is Lyapunov stable and has disjoint periodic orbits arbitrarily close to it. This game has no minimal attractor. For rational payoffs, finite graphs give~$\Sigma^0_3$ upper bounds for testing whether the content of a sink attracts and whether two sinks share a minimal attractor.
\end{abstract}
\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\small\setlength{\baselineskip}{12.2pt}
\tableofcontents
\endgroup

\section{Introduction}
A sequence of unilateral weak improvements can become confined to a group of pure profiles from which no player can move out without losing. In the replicator flow, a trajectory on a mixed face may connect two such groups even when the pure preference graph has no path between them. Can connections run both ways, and which groups can they join?

We show that any grouping is possible. A second question then arises. If the resulting chain component cannot reach another by arbitrarily accurate pseudo-orbits, must the component attract a neighborhood? The answer can be chosen separately for each group, even in games with just two actions per player.

\subsection{Two notions of a sink}

Consider a finite game with players~$i=1,\ldots,n$ and nonempty action sets~$A_i$. Write~$A=\prod_i A_i$ and~$X=\prod_i\Delta(A_i)$ for the pure and mixed profiles, respectively. Extend the payoffs~$u_i$ by independent mixing. The replicator flow~$\varphi_t$ on~$X$ solves
\begin{equation}\label{rd}
 \dot x_{ia}=x_{ia}g_{ia}(x),\qquad g_{ia}(x)=u_i(a,x_{-i})-u_i(x)\,.
\end{equation}
Every product face and its relative interior are invariant in both directions of time. We use the maximum norm and take neighborhoods relative to~$X$.

The \emph{preference graph} has vertex set~$A$. A unilateral change of action gives a directed edge if the deviating player's payoff weakly increases. A tie gives both directions. A \emph{sink equilibrium} is a strongly connected component with no outgoing edge. For such a component~$H$, write
\begin{equation}\label{content}
 K=\cont(H)=\Big\{x\in X:\prod_i\supp x_i\subseteq H\Big\},\qquad
 Z(x)=\sum_{p\in A\setminus H}\prod_i x_{i,p_i}\,.
\end{equation}
The content~$K$ is the union of the faces whose vertices belong to~$H$. It is also the zero set of the probability~$Z$ of play outside~$H$.

Put~$F=\varphi_1$. We write~$x\leadsto y$ if, for every~$\varepsilon>0$, there is an $\varepsilon$-chain
\begin{equation*}
 x=x_0,x_1,\ldots,x_m=y,\qquad m\ge1,\qquad
 \|Fx_j-x_{j+1}\|_\infty<\varepsilon\quad(0\le j<m)\,.
\end{equation*}
A point with~$x\leadsto x$ is \emph{chain recurrent}. Mutual reachability partitions these points into \emph{chain components}. A \emph{sink chain component} reaches no other chain component. A compact invariant set~$D$ is \emph{isolated} if some compact neighborhood~$U$ of~$D$ satisfies
\begin{equation*}
 \Inv_F(U)=\bigcap_{k\in\mathbb Z}F^k U=D\,.
\end{equation*}
Thus every full orbit in~$U$ belongs to~$D$. This is isolation as an invariant set.

A nonempty compact invariant set~$D$ is \emph{attracting} if some neighborhood~$W$ of~$D$ satisfies
\begin{equation}\label{uniform}
 \lim_{t\to\infty}\sup_{x\in W}\dist(\varphi_t x,D)=0\,.
\end{equation}
We allow~$D=X$. A \emph{minimal attractor} is an inclusion-minimal attracting set. This is the uniform convention of~\cite[Definition~3.2]{BS}.

\subsection{Realizing a partition}

\begin{theorem}\label{central}
Let~$S$ be a finite nonempty set, let~$\PP$ be a partition of~$S$, and choose any subcollection~$\II\subseteq\PP$. There exists a finite game with integer payoffs and two actions per player with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Its sink equilibria are indexed by~$S$ and its sink chain components by~$\PP$, each without repetition. For these sets~$H_s$ and~$D_P$,
\begin{equation*}
 H_s\subseteq D_P\quad\Longleftrightarrow\quad s\in P\,.
\end{equation*}
\item The component~$D_P$ is isolated exactly when~$P\in\II$. The sets~$D_P$ for~$P\in\II$ are precisely the minimal attractors.
\item For every~$P\notin\II$, the set~$D_P$ is Lyapunov stable and every neighborhood of~$D_P$ contains a nonstationary periodic orbit disjoint from~$D_P$.
\end{enumerate}
\end{theorem}

Thus among games with~$s$ sink equilibria, the possible numbers~$q$ of sink chain components and~$r$ of minimal attractors are exactly
\begin{equation*}
 1\le q\le s,\qquad 0\le r\le q\,.
\end{equation*}
Corollary~\ref{terminal} gives necessity for arbitrary finite games. In particular, a game may have a single sink chain component and no minimal attractor. The construction allows ties and prescribes the grouping of sinks without specifying the preference graph inside them.

\paragraph{Relation to previous work.}
Biggar and Shames~\cite[Theorems~4.1 and~5.2]{BS} established the existence of sink chain components and proved that the content of a sink equilibrium lies in one chain component. Biggar and Papadimitriou~\cite[Sections~2.2 and~2.3]{BP} disproved the proposed one-to-one correspondence. Their heteroclinic connections force an attracting set containing one sink to contain another. We construct such connections in both directions between successive sinks. The distinction between a sink chain component and a minimal attractor matters here. The existence result of~\cite[Theorem~4.1]{BS} is sometimes stated for minimal attractors~\cite[Appendix~A]{ALM}. Under~\eqref{uniform}, the extra condition is isolation, and Theorem~\ref{fixed:counter} shows that it can fail for every sink chain component.

Two results on the content of a single sink help locate the issue. In the strict four-by-four family of~\cite[Theorem~1.1]{YuanSunThreshold}, the preference graph is fixed. In that paper's notation and parameter range, the content attracts a neighborhood exactly for~$a\le6r$, even though every trajectory except the excluded pure corner approaches it exponentially with a point-dependent prefactor. For general games, the finite tests of~\cite[Theorem~4.3]{YuanSunCertificates} can certify attraction by proving an exponential estimate. Our question is how far an attracting set containing a given sink must extend beyond its content.

\paragraph{Proof strategy.}
Section~\ref{gen:section} identifies that forced set by chain reachability. For the mergers in Section~\ref{merge}, we use a neutral player to reverse the direction of motion on a four-player face. To make isolation fail, Section~\ref{noniso} uses a different neutral parameter. At resonant values there are periodic orbits outside the sink content. Intervening gaps let us place attracting sets arbitrarily close to the content. Section~\ref{combine} combines these games to prove Theorem~\ref{central}. Section~\ref{sec:graphs} considers the inverse problem of recognizing the resulting relations from a rational payoff table.

\section{From sink equilibria to minimal attractors}\label{gen:section}

A pure profile is a fixed point of the replicator flow. For a vertex in a sink equilibrium we will determine exactly which other points must lie in every attracting set containing that vertex. This reduces the search for minimal attractors to a finite order and an isolation test.

\subsection{Trapping neighborhoods}

A set satisfying~\eqref{uniform} is Lyapunov stable, meaning that each neighborhood contains a neighborhood whose forward images all stay in the first. Indeed, uniform attraction controls all sufficiently late times, and continuity on the remaining compact time interval controls initial states sufficiently close to~$D$. Conversely, suppose~$D$ is Lyapunov stable and attracts a neighborhood pointwise. Fix a smaller compact neighborhood within it. Given a tolerance, stability gives a neighborhood from which all future points stay within that tolerance. Each point of the compact neighborhood enters this smaller open neighborhood at some time, as do all sufficiently close initial states at that same time. A finite subcover gives a uniform time bound.

The following test will let us construct attracting sets by following trajectories backward. We include its proof for use on invariant faces as well as on~$X$.

\begin{lemma}[Backward orbits, {\cite[Lemma~2.2]{YuanSunThreshold}}]\label{pre:back}
A nonempty compact invariant set~$D$ is attracting if and only if it has a compact neighborhood~$B$ such that
\begin{equation}\label{backtest}
 \{x:\varphi_{-t}x\in B\text{ for all }t\ge0\}=D\,.
\end{equation}
If~$D$ is attracting and the backward limit set~$\alpha(x)$ meets~$D$, then~$x\in D$.
\end{lemma}
\begin{proof}
Choose~$B$ inside the neighborhood in~\eqref{uniform}. If~$\varphi_{-t_k}x\in B$ along a sequence~$t_k\to\infty$, apply~\eqref{uniform} to those points for times~$t_k$. This gives~$\dist(x,D)=0$ and proves both assertions in the forward direction.

Conversely, assume~\eqref{backtest}. If points arbitrarily close to~$D$ leave~$\operatorname{int} B$, take a sequence approaching~$D$ and stop each trajectory at its first hit of~$\partial B$. The hitting times tend to infinity by invariance and finite-time continuity. A limit of the hit points lies on~$\partial B$ and has its entire backward orbit in~$B$, a contradiction. Thus all forward trajectories from some neighborhood of~$D$ stay in~$B$. Failure of uniform attraction there would give endpoints at times tending to infinity a fixed positive distance from~$D$. A limit of these endpoints again contradicts~\eqref{backtest}.
\end{proof}

We use the trapping neighborhoods of Conley theory~\cite{Conley}. For the time-one map the equivalent condition is
\begin{equation}\label{trap}
 F(B)\subseteq\operatorname{int}B,\qquad D=\bigcap_{k\ge0} F^k B
\end{equation}
for a nonempty compact~$B$. Indeed, the nested images in~\eqref{trap} approach their intersection uniformly, and the intersection is the largest $F$-invariant subset of~$B$. For small~$|s|$, the $F$-invariant set~$\varphi_s D$ lies in~$B$, so it lies in~$D$. Applying the same inclusion to~$-s$ gives equality, hence invariance for all times. Joint continuity on~$[0,1]\times X$ now gives~\eqref{uniform}.

Conversely, choose any open~$O$ containing~$D$ inside the neighborhood in~\eqref{uniform}. Stability gives a compact neighborhood~$B_0$ of~$D$ whose forward images stay in~$O$. Choose~$m\ge1$ with~$F^m B_0\subseteq\operatorname{int}B_0$. Working backward from~$B_m=B_0$, choose compact neighborhoods~$B_j\subseteq O$ of~$F^j B_0$ for~$j=m-1,\ldots,1$ with~$F(B_j)\subseteq\operatorname{int}B_{j+1}$. This is possible since~$F^j B_0$ is compact in~$O\cap F^{-1}(\operatorname{int}B_{j+1})$. The union of~$B_0,\ldots,B_{m-1}$ satisfies~\eqref{trap}, with intersection exactly~$D$ by~\eqref{uniform}.

Intersecting trapping neighborhoods shows that every nonempty finite intersection of attracting sets is attracting. The complement of the basin of a reverse-time attracting set is forward attracting if nonempty. Indeed, for a reverse trapping neighborhood~$B$ the set~$X\setminus\operatorname{int}B$ traps forward. Its invariant core consists of points whose past never enters~$\operatorname{int}B$, exactly the complement in question.

Isolation for the flow and for~$F$ agree on flow-invariant sets. Given an isolating neighborhood for the flow, shrink it so that the images of the smaller neighborhood over~$[0,1]$ stay in the original one. An entire integer orbit in the smaller neighborhood then extends to a full flow orbit in the original one. The converse follows by sampling at integer times.

\subsection{Vertices and faces}

The next argument uses volume preservation on each open face as in~\cite[Lemma~1.1]{YuanSunCertificates}. The inclusion of the content is also a consequence of the more general span theorem of Abbadi, Laraki and Mertikopoulos~\cite[Theorem~2]{ALM}.

\begin{lemma}\label{pre:face}
Every attracting set contains the content of at least one sink equilibrium. An attracting set that contains one vertex of~$H$ contains all of~$\cont(H)$. In particular, if~$\cont(H)$ is attracting, it is a minimal attractor.
\end{lemma}
\begin{proof}
On the relative interior of a product face~$Y$, choose a reference action~$b_i$ in each support. The remaining supported actions give Euclidean coordinates
\begin{equation*}
 z_{ia}=\log\frac{x_{ia}}{x_{ib_i}},\qquad
 \dot z_{ia}=u_i(a,x_{-i})-u_i(b_i,x_{-i})\,.
\end{equation*}
Each velocity is independent of its player's coordinates. The divergence vanishes, so the flow preserves Lebesgue volume in these coordinates.

Let~$D$ be attracting. On every face~$Y$ meeting~$D$, the set~$D\cap Y$ attracts a relative neighborhood uniformly. Indeed, a sequence in~$Y$ approaching~$D$ must approach~$D\cap Y$ by compactness. Choose a face of least dimension meeting~$D$. Then~$D\cap Y$ is contained in the relative interior. If the dimension were positive, take a compact trapping neighborhood~$B$ there. In log-ratio coordinates~$F(B)$ is compact in the nonempty bounded open set~$\operatorname{int}_Y B$. Its complement in that open set is nonempty and open, hence has positive volume. This contradicts preservation of the finite volume of~$B$. Thus~$D$ contains a vertex.

Every point on the open edge of a strict improvement has the tail as its backward limit. If the tail is in~$D$, Lemma~\ref{pre:back} puts the open edge in~$D$, and closedness gives the head. A tied edge consists entirely of fixed points, so its intersection with~$D$ is relatively open by attraction and closed by compactness. Hence~$D$ is closed under weak improvements and contains a sink equilibrium. Meeting a vertex of any such~$H$ suffices to include all its vertices.

Fix a sink equilibrium~$H\subseteq D$ and induct on dimension over the faces with all vertices in~$H$. Suppose~$\partial Y\subseteq D$, where the boundary is taken in the affine hull. If~$D$ misses a point of~$Y$, choose a compact trapping neighborhood~$B$ of~$D\cap Y$ in~$Y$ missing a small relative ball. Then~$Y\setminus\operatorname{int}_Y B$ is compact in the relative interior of~$Y$, has nonempty interior and is mapped strictly inside itself by~$F^{-1}$. This contradicts volume preservation in reverse time. Thus~$D$ contains~$\cont(H)$. Any attracting subset of~$\cont(H)$ contains a vertex, which proves minimality when the content attracts.
\end{proof}

\subsection{The order on sink equilibria}

The time-one convention gives the same chain components and order as the long flow segments of~\cite[Definitions~3.6--3.7]{BS}. To see this, divide a segment of length~$t$ into~$\lceil t\rceil$ equal parts. Their lengths approach one uniformly as the minimum allowed segment length tends to infinity. Using half the error tolerance at the original jumps converts long segments into a time-one chain. Conversely, from a chain recurrent starting point we can prepend as many fine time-one loops as needed. For a prescribed minimum duration~$T>0$, put~$m=\lceil T\rceil$ and group the resulting steps into blocks of lengths between~$m$ and~$2m-1$. Uniform continuity over these finitely many iterates makes the error of each block arbitrarily small. Applying this first to loops and then to chains from recurrent points gives the assertion.

List the sink equilibria as~$H_1,\ldots,H_s$ and choose~$h_i\in H_i$. Write
\begin{equation*}
 D(x)=\{y:x\leadsto y\},\qquad D_i=D(h_i),\qquad
 i\preceq j\quad\Longleftrightarrow\quad h_j\in D_i\,.
\end{equation*}
This is a preorder since pure profiles are fixed and chains concatenate. Identify indices related in both directions. A class in the resulting partial order is \emph{maximal} if it has no strict successor.

\begin{theorem}\label{gen:main}
The minimal attractors are precisely the isolated sets~$D_i$ belonging to maximal classes, one per such class. Two sink equilibria lie in a common minimal attractor if and only if their indices belong to the same maximal class and its set~$D_i$ is isolated. In particular,
\begin{equation*}
 \cont(H_i)\text{ is a minimal attractor}
 \quad\Longleftrightarrow\quad D_i=\cont(H_i)\text{ and }\cont(H_i)\text{ is isolated}\,.
\end{equation*}
\end{theorem}
\begin{proof}
For any chain recurrent~$x$ we first prove the time-one form of~\cite[Lemma~3.9]{BS},
\begin{equation}\label{id:intersection}
 D(x)=\bigcap\{D:D\text{ is attracting and }x\in D\}\,.
\end{equation}
Every set in this intersection has arbitrarily small trapping neighborhoods~$B$. Sufficiently fine chains starting at~$x$ stay in each chosen~$B$, since~$F(B)$ is compact in~$\operatorname{int}B$. This proves one inclusion.

If~$y\notin D(x)$, choose~$\varepsilon>0$ for which no $\varepsilon$-chain reaches~$y$ from~$x$. Let~$U$ be the set reachable from~$x$ with error less than~$\varepsilon/2$. Varying the last jump shows that~$U$ is open and~$y\notin\overline U$. Appending a step from an endpoint close to~$z\in\overline U$ gives~$Fz\in U$. To see that the attracting set of~$\overline U$ contains~$x$, fix~$m\ge1$ and take loops at~$x$ with errors tending to zero. Repeat them to make their lengths greater than~$m$. The points~$m$ steps before the end lie in~$U$ for all sufficiently fine loops and converge to~$F^{-m}x$ by continuity of~$F^{-1}$. Since~$x\in U$ by recurrence, every backward iterate of~$x$ lies in~$\overline U$. This proves~\eqref{id:intersection}.

By Lemma~\ref{pre:face}, $D_i$ is independent of the representative and contains~$\cont(H_i)$. Also~$i\preceq j$ implies~$D_j\subseteq D_i$. In particular, equivalent indices give the same set. Each~$D_i$ is compact and flow-invariant. Every neighborhood of it contains a finite intersection of the attracting sets in~\eqref{id:intersection}, by compactness of the complement of an open neighborhood. If~$D_i$ is isolated, take this finite intersection inside an isolating neighborhood. Being invariant and containing~$D_i$, it must equal~$D_i$. Conversely, every attracting set is isolated by~\eqref{trap}. Thus
\begin{equation}\label{isoiff}
 D_i\text{ is attracting}\quad\Longleftrightarrow\quad D_i\text{ is isolated}\,.
\end{equation}

Every minimal attractor~$D$ contains some~$h_i$ by Lemma~\ref{pre:face}. Its intersection with any attracting set containing~$h_i$ is attracting, hence equals~$D$. Formula~\eqref{id:intersection} gives~$D=D_i$. For each~$j$ with~$i\preceq j$, the same argument gives~$D=D_j$, proving maximality. Conversely, if the class is maximal and~$D_i$ is isolated, every attracting subset of~$D_i$ contains some~$h_j$ and therefore contains~$D_j=D_i$. This proves the classification. The last equivalence follows from~\eqref{isoiff} and Lemma~\ref{pre:face}.
\end{proof}

\begin{corollary}\label{terminal}
The sets~$D_i$ of the maximal classes are precisely the sink chain components. Each is Lyapunov stable. The number of minimal attractors equals the number of isolated sink chain components.
\end{corollary}
\begin{proof}
Every point~$x$ reaches a chain recurrent point~$z$. Take any accumulation point of~$F^n x$ as~$n\to\infty$. Approximate the last step by~$z$ to reach it, and use two well-separated visits near~$z$ to form arbitrarily fine loops by adjusting the first and last steps. Every finite intersection in~\eqref{id:intersection} for~$z$ contains a representative~$h_j$ by Lemma~\ref{pre:face}. There are finitely many representatives, so one belongs to the whole intersection. Thus every point reaches some~$h_j$.

If the class of~$i$ is maximal, each~$y\in D_i$ reaches a representative~$h_j$ and hence reaches~$h_i$ by maximality. Thus all of~$D_i$ is a single chain component, with no outgoing reachability. Conversely, a sink chain component reaches a representative and must contain it. Its class is maximal, giving the converse. Finally, the finite intersections used in the proof of~\eqref{isoiff} are stable and contain~$D_i$. Taking one inside any prescribed neighborhood of~$D_i$ proves stability. The count follows from Theorem~\ref{gen:main}.
\end{proof}

\section{Merging any number of sink equilibria}\label{merge}

We first make the merger isolated. A neutral player selects the direction of a heteroclinic connection. Each trajectory sees a constant value of the neutral coordinate, but chains can change it at stationary profiles. A strictly increasing function on nonstationary trajectories will guarantee isolation.

\begin{lemma}\label{grad}
If a continuous real function increases strictly along every nonstationary trajectory of a finite game's replicator flow, there are only finitely many attracting sets and every~$D_i$ is attracting.
\end{lemma}
\begin{proof}
Suppose~$A\subsetneq B$ are attracting and take~$x\in B\setminus A$. By Lemma~\ref{pre:back}, $\alpha(x)\subseteq B\setminus A$. On~$\alpha(x)$ the function is constant, equal to its limit along the past of~$x$. Invariance and strict increase force every point of~$\alpha(x)$ to be stationary.

The stationary set is compact and semialgebraic by~\eqref{rd}, hence has finitely many connected components~\cite[Theorem~2.23]{Coste}. Its intersection with an attracting set is relatively open and closed in the stationary set. This intersection is nonempty by Lemma~\ref{pre:face}. If two attracting sets have the same stationary points, intersect them and apply the preceding strict-inclusion argument to each. They coincide. Only finitely many choices of stationary components are possible, and~\eqref{id:intersection} now expresses each~$D_i$ as a finite intersection.
\end{proof}

\begin{proposition}\label{merge:many}
For each integer~$r\ge1$ there is a game with integer payoffs and at most \mbox{$4(r-1)+1$} binary players that has exactly~$r$ sink equilibria, all in one isolated sink chain component.
\end{proposition}
\begin{proof}
For~$r=1$ use one indifferent player. For~$r\ge2$ take~$N=4(r-1)$ active players and one indifferent player who plays~$1$ with probability~$s$. For an active player let~$j$ count the other active players choosing~$1$. Give action~$0$ payoff zero and action~$1$ payoff~$d_j$, where for~$0\le k\le r-2$,
\begin{equation}\label{layers}
 (d_{4k},d_{4k+1},d_{4k+2},d_{4k+3})=(4s,-1,1,-4(1-s))\,.
\end{equation}
The values at~$s=0,1$ specify the pure payoffs.

Let the layer of a pure profile be the total number~$j$ of active players choosing~$1$. The sink equilibria are the bands
\begin{equation*}
 H_k=\{\text{profiles in layers }j\text{ with }|j-4k|\le1\},\qquad 0\le k<r\,.
\end{equation*}
Every intervening layer~$4k+2$ has edges to both neighboring bands with no return edge. Within a band each adjacent-layer move can be made a tie by choosing the appropriate neutral action, and the neutral player can switch freely. In a central layer~$4k$, any exchange of a zero and a one can pass through a neighboring layer in the band. Each extreme central layer has only one configuration of the active players. Every other profile in the band connects to its central layer. This proves the assertion about the graph.

For fixed~$s$ put~$\Pi_s(0)=0$ and~$\Pi_s(j+1)-\Pi_s(j)=d_j$. The expected value~$\Phi(x,s)$ of~$\Pi_s$ under independent mixing has partial derivative~$\partial_{x_i}\Phi$ equal to player~$i$'s payoff difference, where~$x_i$ is the probability of action~$1$. Since~$s$ is constant along trajectories,
\begin{equation*}
 \dot\Phi=\sum_{i=1}^N x_i(1-x_i)(\partial_{x_i}\Phi)^2\,.
\end{equation*}
It vanishes only at stationary profiles. Lemma~\ref{grad} therefore gives isolation of all the reachable sets of sink representatives.

To join adjacent bands, fix~$4k$ active players at~$1$ and~$N-4k-4$ at~$0$. The four remaining players have an invariant diagonal, on which each plays~$1$ with probability~$z$. At~$s=1$, averaging~\eqref{layers} over the other three players gives
\begin{equation*}
 \dot z=z(1-z)^2\big[4(1-z)^2-3z(1-z)+3z^2\big]>0\qquad(0<z<1)\,.
\end{equation*}
The quadratic form in brackets is positive definite. The interior diagonal connects layer~$4k$ to layer~$4k+4$. Since~$d_{4k+3-j}(0)=-d_{4k+j}(1)$ for~$0\le j\le3$, complementing the four mixing players gives the reverse connection at~$s=0$. Any attracting set containing either band contains the other by Lemma~\ref{pre:back} and closedness at the forward endpoint. By~\eqref{id:intersection} all the representatives have the same reachable set, which proves the claim by Corollary~\ref{terminal}.
\end{proof}

\section{A stable sink chain component without isolation}\label{noniso}

The next game separates stability from attraction even when the preference graph has a unique sink equilibrium. We give an explicit upper bound on the number of players required.

\begin{theorem}\label{fixed:counter}
There is a rational game with~$356$ binary players and a unique sink equilibrium~$H$ such that~$D(h)=\cont(H)$ for every~$h\in H$. This sink chain component is Lyapunov stable. Every neighborhood of it contains a nonstationary periodic orbit disjoint from it. The game has no minimal attractor.
\end{theorem}

We will arrange that~$K=\cont(H)$ is given by the vanishing of a product~$V$ of action probabilities. An indifferent player supplies a constant parameter~$a$. At a sequence of resonant values tending to zero, periodic orbits with~$V>0$ approach~$K$. Between successive resonances lie intervals on which every backward orbit that stays near~$K$ must belong to~$K$. These intervals allow us to shrink attracting sets around~$K$ without crossing a nearby periodic orbit.

\subsection{Two oscillators and a phase constraint}

Write~$J(v_1,v_2)=(-v_2,v_1)$ and~$\mathbf e=(1,0)$. For fixed~$0<a\le1$ let~$C,D\in\R^2$, put~$v=C_1$, and consider
\begin{equation}\label{eq:osc}
 \frac{dC}{ds}=aJC,\qquad \frac{dD}{ds}=(JC)_1 JD\,.
\end{equation}
The radii are constant, and for~$D\ne0$ the angle through which it turns equals the change of~$v$ divided by~$a$. We use six tests~$U_1,\ldots,U_6$, in the order
\begin{equation}\label{six}
 \pm(|C|^2-1),\qquad \pm(|D|^2-1),\qquad
 (v-j)^2-a^2|D-\mathbf e|^2\quad(j=0,1)\,,
\end{equation}
where~$|\cdot|$ denotes Euclidean length. Call an entire solution \emph{strong} if every test is nonnegative at all times and \emph{weak} if each is at least~$-a^6/8$ at all times. The last two tests force~$D$ close to~$\mathbf e$ at two distinct phases of the first oscillator.

\begin{lemma}\label{osc:gaps}
At~$a=1/(2\pi n)$ for any integer~$n\ge1$ there is a nonstationary periodic strong solution. For every sufficiently large integer~$j$, there is no weak solution for any~$a$ in the closed interval
\begin{equation}\label{gaps}
 [l_j,b_j]=\left[\frac1{2\pi(j+3/4)},\frac1{2\pi(j+1/4)}\right]\,.
\end{equation}
\end{lemma}
\begin{proof}
Take~$C$ on the unit circle and identify the plane with~$\mathbb C$. The function~$D=\exp(\mathrm i v/a)$ solves the second equation. At resonance~$\exp(\mathrm i j/a)=1$ for~$j=0,1$, hence~$|D-\mathbf e|\le |v-j|/a$. This gives a periodic strong solution.

For a weak solution with~$a\le1/2$, each radius differs from one by at most~$a^6$. During a quarter turn let~$v$ increase from zero to~$|C|$, and write~$D_-,D_+$ for the endpoint vectors. The last two tests give
\begin{equation*}
 |D_--\mathbf e|\le a^2,\qquad |D_+-\mathbf e|\le a^{-1}\sqrt{a^{12}+a^6}\le2a^2\,.
\end{equation*}
Since~$D_+=\exp(\mathrm i |C|/a)D_-$, the triangle inequality gives
\begin{equation*}
 |\exp(\mathrm i/a)-1|
 \le \frac{\big|1-|C|\big|}{a}+|D_+-\mathbf e|+|D_--\mathbf e|\le4a^2\,.
\end{equation*}
For~$\theta=\dist(1/a,2\pi\mathbb Z)\le\pi$ the left side is~$2\sin(\theta/2)\ge2\theta/\pi$. Thus~$\theta\le2\pi a^2$, whereas~\eqref{gaps} requires~$\theta\ge\pi/2$.
\end{proof}

\subsection{A rational payoff table}\label{table}

We specify the game in \emph{backward time}~$t$, using primes for derivatives. For a probability~$p$ let~$\ell(p)=\log(p/(1-p))$. An equation~$\ell(p)'=G$ means~$p'=p(1-p)G$, including at the endpoints. If~$G$ is independent of~$p$ and separately affine in all other probabilities, set the forward payoff of action~$0$ equal to zero and that of action~$1$ equal to~$-G$ on pure opponent profiles. Independent mixing then gives exactly this equation.

The first~$m$ players have probabilities~$x_i$. Write
\begin{equation*}
 m=256,\qquad h=\frac1{100m},\qquad \eta=\frac1{10^5m^2},\qquad
 D_*=m-\frac32,\qquad V=\prod_{i=1}^m x_i\,.
\end{equation*}
The other players impose the phase constraints on backward orbits with small positive~$V$. The table lists all players. Each is described by the probability of action~$1$ or its centered value.
\begin{center}
\begin{tabular}{@{}lr@{}}
\hline
Role & Players\\
\hline
Coordinates~$x_1,\ldots,x_m$ & 256\\
Neutral parameters~$A_0,\ldots,A_8,\widehat A_0,\ldots,\widehat A_7$ & 17\\
Three copies of each of four oscillator coordinates & 12\\
Seven triples testing inequalities & 21\\
Players testing equalities & 38\\
Neutral control~$u$, two matching-pennies players, nine neutral bits & 12\\
\hline
Total & 356\\
\hline
\end{tabular}
\end{center}

\paragraph{The oscillator coordinates.}
All neutral players receive zero. Put~$a=A_0\in[0,1]$ and~$\mu=2u-1$. Equality tests will force~$A_j=a^{2^j}$ on the relevant orbits. Write
\begin{equation*}
 (C_1,C_2,D_1,D_2)=(4y_1-2,4y_2-2,4y_3-2,4y_4-2)\,.
\end{equation*}
Define~$P_i(y,a)$ by dividing the corresponding right side of~\eqref{eq:osc} by four after this substitution. For each~$i$ take three copies~$y_{i,1},y_{i,2},y_{i,3}$ of~$y_i$. When the three copies in every group agree, prescribe
\begin{equation}\label{osc:cl}
 \ell(y_i)'=\mu\gamma A_2 A_3 P_i(y,a)\prod_{k\ne i}y_k(1-y_k)\,.
\end{equation}
Multiplication by~$y_i(1-y_i)$ gives all four equations the same time factor. Here~$\gamma>0$ and the constant~$\epsilon>0$ below will be fixed explicitly.

The polynomial~$P_i$ omits~$y_i$, and each other~$y_k$ occurs in the right side of~\eqref{osc:cl} with degree at most three. Expand and replace every power~$y_k^d$ by
\begin{equation}\label{polarization}
 \binom{3}{d}^{-1}\sum_{\substack{I\subseteq\{1,2,3\}\\ |I|=d}}\ \prod_{l\in I}y_{k,l}\,.
\end{equation}
Use the resulting common right side for each copy in group~$i$. It is separately affine and agrees with~\eqref{osc:cl} on synchronized triples. Apply the same rule to~\eqref{six} after replacing~$a^2$ by~$A_1$, and denote the resulting tests by~$\widetilde U_j$.

\paragraph{Testing inequalities and equalities.}
For each of the six tests use three players~$r_{j,i}$, and introduce an additional triple~$r_{*,i}$ to test the size of~$V$. For~$\{i,k,l\}=\{1,2,3\}$ put
\begin{equation}\label{triple}
\begin{aligned}
 \ell(r_{j,i})'&=\mu\big[(r_{j,k}-1/2)(r_{j,l}-1/2)-\epsilon\widetilde U_j\big],
     &&1\le j\le6\,,\\
 \ell(r_{*,i})'&=\mu\big[(r_{*,k}-1/2)(r_{*,l}-1/2)+\epsilon(\tau-V)\big],
     &&\tau=\frac14\left(\frac h{m-1}\right)^m A_8\,.
\end{aligned}
\end{equation}
On a synchronized triple the quadratic term is a square. Thus when~$\mu$ is positive, a sustained violation of an inequality forces the common log odds upward.

For each equality~$p=q$ to be tested, give one new player~$e$ the equation~$\ell(e)'=\mu(p-q)$. First test
\begin{equation}\label{neutral}
 A_j=\widehat A_j,\qquad A_{j+1}=A_j\widehat A_j\qquad(0\le j\le7)\,.
\end{equation}
In each oscillator group and each testing triple, test equality of the second and third coordinates to the first, separately. This gives~$16+8+14=38$ players. Within a group, the hypersurface where two copies agree is invariant, since their probability derivatives agree there. By uniqueness, no tested difference changes sign.

\paragraph{Controlling the coordinates defining the sink.}
Two matching-pennies players have centered probabilities~$z,w$ in~$[-1,1]$, each twice the corresponding probability minus one. Set
\begin{equation*}
 z'=(1-z^2)w,\qquad w'=-(1-w^2)z\,.
\end{equation*}
The log-odds derivatives of the underlying probabilities are~$2w$ and~$-2z$. The product~$(1-z^2)(1-w^2)$ is constant and positive in the interior. Thus~$z$ has a bounded primitive, since~$(\operatorname{arctanh}w)'=-z$. On the boundary either~$z$ is fixed at an endpoint or~$w=\pm1$ drives~$z$ to an endpoint.

Let~$\mathcal R$ consist of the~$21+38=59$ testing probabilities, including the equality players. Form a list by taking two copies of each entry
\begin{equation}\label{controls}
 2\mu-1,\qquad 1\pm2z,\qquad 1\pm4(r-1/2)\quad(r\in\mathcal R)\,.
\end{equation}
There are~$242$ entries. Pad the list with ones to length~$m$ and call its entries~$G_i$. Set~$\sigma_i=-1$ for the two entries~$1-2z$ and~$\sigma_i=1$ otherwise. Read the nine neutral bits as a binary integer, keeping values from~$0$ to~$m$ and sending all larger values to zero. Write~$\omega_i$ for the probability of output~$i$ under independent mixing. These probabilities are constant along each orbit. Put
\begin{equation}\label{osc:x}
 B_i=haG_i+aD_*\sigma_i z\omega_i,\qquad
 X_i=\ell(x_i),\qquad X_i'=-B_i+\sum_{k\ne i}x_k\,.
\end{equation}
The nine bits allow any single coordinate to receive the full term of size~$aD_*$ at a pure profile. Along an interior matching-pennies orbit its time integral stays bounded. Duplicating each test in~\eqref{controls} will let two distinct coordinates sustain each other's growth.

\paragraph{Rational constants.}
All the right sides for the log odds are separately affine in opponents' probabilities. In particular the products in~\eqref{neutral} use distinct players and~\eqref{polarization} uses distinct copies in each monomial. We have~$|hG_i|\le3/(100m)<1/(8m)$. We may take
\begin{equation}\label{constants}
 M=22,\qquad L=1,\qquad c_0=\frac18,\qquad
 \epsilon=\frac{\eta^2}{4M},\qquad \gamma=\frac{\epsilon c_0^2}{128L}\,.
\end{equation}
Indeed, a polarized square of a shifted coordinate is the average of products of two distinct shifted copies. Each coordinate of~$C,D$ lies in~$[-2,2]$. Thus the first four tests have absolute value at most~$9$ and the last two at most~$9+(9+4)=22$, even off the synchronized set. Also~$|\tau-V|\le1$.

When the oscillator copies agree and~\eqref{neutral} holds, the vector field in~\eqref{eq:osc} is multiplied by
\begin{equation}\label{clock}
 \frac{ds}{dt}=\mu\gamma a^{12}\prod_{k=1}^4 y_k(1-y_k)\,.
\end{equation}
The two squared norms have zero derivative. In oscillator time~$|dv/ds|\le2$ and~$|dD_1/ds|\le4$. Using~$|D-\mathbf e|^2=|D|^2-2D_1+1$ gives~$|dU_j/ds|\le 2\cdot3\cdot2+2\cdot4=20$. Since the multiplier has absolute value at most~$\gamma a^{12}/256$, we obtain
\begin{equation}\label{slow}
 |U_j'|\le L\gamma a^{12}\,.
\end{equation}
The estimates also hold when the multiplier vanishes. All pure payoffs are rational. The resonant values involving~$\pi$ enter only through mixed initial conditions.

\paragraph{The pure graph.}
With the pure values of the~$x_i$ fixed, all remaining pure profiles communicate. The four corners of matching pennies form a directed cycle. Neutral players can switch at will. Each oscillator or testing player's payoff difference has the factor~$\mu$ and the remaining factor is independent of~$u$. Switching~$u$ between zero and one therefore makes either desired move a weak improvement.

Player~$i$ among the first~$m$ has forward payoff difference~$B_i-\sum_{k\ne i}x_k$. If at most~$m-2$ others play~$1$, choose~$a=\omega_i=1$. Taking~$z=\sigma_i$ makes entry strictly profitable, since~$D_*-1/(8m)>m-2$. Taking~$z=-\sigma_i$ makes exit strictly profitable. If all~$m-1$ others play~$1$, entry is always strictly unprofitable, since~$D_*+1/(8m)<m-1$. Thus all pure profiles except the layer~$V=1$ communicate via the all-zero configuration of the first~$m$ players. No edge enters the excluded layer from outside, and every vertex there has an exit. The unique sink equilibrium~$H$ consequently has content~$K=\{V=0\}$.

\subsection{Excluding backward orbits in the gaps}

Put~$\rho=1-1/(4(m-1))$, so~$(m-1)\rho>D_*+1/(8m)$. For~$V>0$ the probability equations give
\begin{equation}\label{vprime}
 \frac{V'}V=\sum_{i=1}^m (1-x_i)\left(\sum_{k\ne i}x_k-B_i\right)\,.
\end{equation}
This holds even when some~$x_i=1$. If~$\rho\le V<1$, every~$x_i\ge\rho$, so~$V'>0$ and every finite~$X_i$ increases at a rate bounded away from zero. Thus~$V\to1$ in backward time. The next lemma restricts the orbits that never reach this region.

\begin{lemma}\label{osc:exc}
Suppose a backward half-orbit satisfies~$0<V\le\rho$ for its entire duration. Then
\begin{enumerate}[label=\textup{(\roman*)}]
\item $a>0$ and~$V\le a$ throughout the half-orbit,
\item equation~\eqref{eq:osc} has a weak solution at this~$a$,
\item for every~$0<b\le a$, the half-orbit has a point with~$V>\delta(b)$, where
\begin{equation}\label{delta}
 \delta(b)=\frac18\left(\frac{hb}{m-1}\right)^m\,.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{No~$x_i$ can converge to one.}
If~$V>a$ at any time, each sum in parentheses in~\eqref{vprime} is at least~$(m-1)V-a(D_*+1/(8m))>0$. As~$V$ increases this lower bound persists, so all finite log odds tend to infinity. This contradicts~$V\le\rho$ and proves~\textup{(i)}.

Suppose~$q$ of the~$x_i$ tend to one, with~$1\le q<m$. Among the others choose~$i$ with~$\omega_i\le1/(m-q)$. Since~$q(m-q)\ge m-1$,
\begin{equation*}
 B_i\le\frac1{8m}+\frac{D_*}{m-q}<q\,.
\end{equation*}
The~$q$ coordinates alone eventually make~$X_i'$ uniformly positive if~$x_i$ is not already one. Repeating this step forces~$V\to1$. Thus no~$x_i$ tends to one and all~$X_i$ are finite.

\emph{The copies synchronize in the limit.}
If matching pennies is on the boundary, then~$z\to1$ or~$z\to-1$. In the first case take an entry~$1-2z$, in the second an entry~$1+2z$. The sign~$\sigma_i$ makes the second term of~$B_i$ eventually nonpositive and the first bounded above by a negative constant. This forces~$x_i\to1$. Hence matching pennies is interior and~$z$ has a bounded primitive.

If any expression in~\eqref{controls} is eventually nonpositive, consider the two indices carrying it. Integration of~\eqref{osc:x} gives lower bounds on both log odds, since~$\omega_i$ is constant and the integral of~$z$ is bounded. Both probabilities then have positive lower bounds. Each contributes to the other's sum in~\eqref{osc:x}, so a second integration forces both log odds to infinity. Consequently~$\mu>1/2$, and no testing probability can be fixed at an endpoint or converge to one of the two endpoints.

Each equality player's log odds are monotone, since its tested difference has fixed sign. They have a finite limit by the endpoint exclusion. Its tested difference is therefore absolutely integrable and tends to zero by uniform continuity along the compact flow. The neutral differences are constant, so~\eqref{neutral} holds from the start. In particular~$A_2A_3=a^{12}$ and~$A_8=a^m$. On the limit set~$\mathcal L$ of the backward half-orbit all copies agree within each group.

\emph{Bounds on the testing triples.}
If all three members of a triple ever exceed~$3/4$, their log odds thereafter increase at rates bounded below by a positive constant, since~$\epsilon M=\eta^2/4$. This would force convergence to one. Thus the common value on~$\mathcal L$ is at most~$3/4$. At all sufficiently late times the spread within each triple is less than~$1/32$. If one member is then at most~$1/4$, the other two are at most~$9/32$. The log odds of the first have derivative at least~$\mu((7/32)^2-\epsilon M)>0$ as long as it remains there. It must reach~$1/4$ in finite time and cannot cross back. All common values on~$\mathcal L$ therefore belong to~$[1/4,3/4]$.

\emph{The phase and size tests.}
Take any full orbit in the compact invariant set~$\mathcal L$. If some~$U_j<-c_0 a^6$ at one time, then for the next~$16/(\epsilon c_0a^6)$ units of backward time it remains below~$-c_0a^6/2$. Indeed, by~\eqref{slow} the change is at most
\begin{equation*}
 L\gamma a^{12}\frac{16}{\epsilon c_0a^6}=\frac{c_0a^6}{8}\,.
\end{equation*}
By~\eqref{triple} the corresponding common log odds increase by at least~$4$, exceeding the available range~$2\log 3$. Thus all six weak inequalities hold. The first four give~$|C|,|D|\le\sqrt{9/8}$ and hence~$y_i\in[1/8,7/8]$. For fixed~$a>0$ the clock~\eqref{clock} now has a strictly positive lower bound, so the solution in oscillator time is defined on the entire real line. This proves~\textup{(ii)}.

Finally, if~$V\le\delta(b)$ throughout the half-orbit for~$0<b\le a$, the same bound holds on~$\mathcal L$. There~$\tau\ge2\delta(b)$, so~$\tau-V\ge\delta(b)>0$. The common log odds of the extra triple have derivative at least~$\mu\epsilon\delta(b)$, again impossible. This proves~\textup{(iii)}.
\end{proof}

\subsection{Periodic orbits at resonance}\label{cycles}

At~$a=1/(2\pi n)$ take~$u=1$, $\omega_0=1$ and~$z=w=0$. Impose~\eqref{neutral}, synchronize all groups and set the equality players to~$1/2$. The strong solution of Lemma~\ref{osc:gaps} gives a nonconstant periodic forcing of period~$T>0$ in backward time, since the factor in~\eqref{clock} is positive and periodic in the oscillator phase. We must find a periodic response of the~$x_i$ and of the seven common testing probabilities~$r_j$, including~$r_*$. The difficulty is that the mean log odds move outward at both ends of the desired interval.

Set
\begin{equation*}
 q_0=\frac{ha}{m-1},\quad X_0=\ell(q_0),\quad
 b=\frac1m\sum_i X_i-X_0,\quad Y_i=X_i-X_0-b,\quad
 \Delta=\max_i Y_i-\min_i Y_i\,.
\end{equation*}
Thus~$\sum_iY_i=0$. Consider the compact convex region in this subspace given by
\begin{equation}\label{osc:bounds}
 |b|\le b_0=\frac1{10m},\qquad \Delta\le\frac1{100m},\qquad
 \frac12-\eta\le r_j\le\frac12\,.
\end{equation}
There~$|X_i-X_0|\le\alpha=11/(100m)$. Since~$d\log x_i/dX_i=1-x_i$,
\begin{equation*}
 q_0e^{-\alpha}\le x_i\le q_0e^\alpha,\qquad
 V\ge q_0^m e^{-11/100}>\frac14q_0^m=\tau\,.
\end{equation*}
Each~$r_j$ has nonpositive derivative at its upper face by the strong inequalities and~$V>\tau$. At the lower face the square in~\eqref{triple} equals~$\eta^2>\epsilon M$, so the derivative is strictly positive.

On this region~$|B_i-ha|\le4\eta ha$ by~\eqref{controls}. Throughout the log-odds interval,
\begin{equation*}
 \frac{dx_i}{dX_i}=x_i(1-x_i)\ge q_0(e^{-\alpha}-q_0)>q_0/2\,.
\end{equation*}
For every maximizing index~$i$ and minimizing index~$k$, the difference~$Y_i'-Y_k'$ equals~$B_k-B_i-(x_i-x_k)$. The upper right derivative on~$\Delta=1/(100m)$ therefore satisfies
\begin{equation}\label{spread}
 D^+\Delta\le -q_0\Delta/2+8\eta ha
 =ha\left(-\frac1{200m(m-1)}+8\eta\right)<0\,.
\end{equation}
In contrast, when~$b=b_0$, all~$X_i-X_0\ge9/(100m)$, so
\begin{equation}\label{outward}
 b'=\frac{m-1}{m}\sum_i x_i-\frac1m\sum_i B_i
 \ge ha\left(\frac9{200m}-4\eta\right)>0\,.
\end{equation}
At~$b=-b_0$, all~$X_i-X_0\le-9/(100m)$ and the same derivative bound for~$x_i$ gives~$b'\le-ha(9/(200m)-4\eta)<0$.

Let~$\pi$ be projection onto~$[-b_0,b_0]$. In the right sides of the equations for~$(b,Y,r)$ replace~$b$ by~$\pi(b)$. The bounds on~$Y,r$ now persist even if~$b$ leaves its interval. Indeed, the locally Lipschitz field preserves~$\sum_iY_i=0$ and points inward or tangentially on every face of the polytope for~$(Y,r)$. To see why tangency suffices, project a point orthogonally onto this polytope in Euclidean space. Its displacement from the projection has nonpositive scalar product with the field at the projection, by the active face inequalities. Local Lipschitz continuity then bounds the derivative of the squared Euclidean distance by a constant times that squared distance. Gronwall's inequality gives invariance. All derivatives remain bounded over the required time interval.

Apply Brouwer's fixed point theorem on~\eqref{osc:bounds} to the continuous self-map
\begin{equation*}
 (b(0),Y(0),r(0))\longmapsto
 \big(\pi(2b(0)-b(T)),Y(T),r(T)\big)\,.
\end{equation*}
At~$b(0)=b_0$ the modified equation forces~$b$ to keep increasing, so the first output is strictly below~$b_0$. At the other endpoint the output is strictly above~$-b_0$. Thus at a fixed point~$b(0)$ is interior and~$b(T)=b(0)$. A trajectory touching an endpoint would continue outward and could never return. The fixed point trajectory therefore solves the original equations throughout. Periodicity of the forcing yields a nonstationary periodic orbit of the full game.

On this orbit~$V>0$, and each~$x_i\le q_0e^\alpha$. Setting just one of these probabilities to zero gives a point of~$K$. As~$n\to\infty$, the maximum distance of the orbit to~$K$ tends to zero.

\subsection{Shrinking attracting sets}

\begin{proof}[Proof of Theorem~\ref{fixed:counter}]
For each sufficiently late gap~$[l_j,b_j]$ of Lemma~\ref{osc:gaps}, let~$q_j(a)$ equal~$\rho$ for~$a\le l_j$ and~$\delta(b_j)$ for~$a\ge b_j$, interpolating linearly between them. Define
\begin{equation*}
 \mathcal B_j=\{V\le q_j(a)\},\qquad
 \mathcal A_j=\{x:\varphi_{-t}x\in\mathcal B_j\text{ for all }t\ge0\}\,.
\end{equation*}
The parameter~$a$ is constant on each orbit. In the gap, Lemmas~\ref{osc:gaps} and~\ref{osc:exc}\textup{(ii)} exclude every point of~$\mathcal A_j$ with~$V>0$. For~$a\ge b_j$, part~\textup{(iii)} gives the same conclusion. Thus on all these slices~$\mathcal A_j$ coincides with~$K$.

For~$a\le l_j$, the forward field points strictly into~$\{V\le\rho\}$ at~$V=\rho$ by~\eqref{vprime}. This slice is forward invariant, and its points with an entire past in the slice form an invariant set missing the boundary~$V=\rho$. Consequently~$\mathcal A_j$ is compact, invariant and contained in~$\operatorname{int}\mathcal B_j$. Lemma~\ref{pre:back} makes it attracting. Part~\textup{(i)} of Lemma~\ref{osc:exc} now gives
\begin{equation*}
 K\subseteq\mathcal A_j\subseteq\{V\le l_j\}\,.
\end{equation*}
Since~$l_j\to0$, every neighborhood of~$K$ contains such an attracting set. Hence~$K$ is stable and~\eqref{id:intersection} gives~$D(h)\subseteq K$ for each~$h\in H$. The reverse inclusion follows from Lemma~\ref{pre:face}. The periodic orbits of Section~\ref{cycles} exclude isolation. As~$H$ is unique, Corollary~\ref{terminal} excludes every minimal attractor.
\end{proof}

\section{Prescribing the mergers and isolation}\label{combine}

We use independent games to assign isolation to one block at a time. A second construction lets the blocks coexist without allowing arbitrarily fine chains to pass from one to another.

\begin{lemma}[Independent products]\label{prod}
Let~$h,h'$ be pure profiles in two games. In their product, with disjoint player sets and each payoff depending only on its own game,
\begin{equation*}
 D(h,h')=D(h)\times D(h')\,.
\end{equation*}
The product set is isolated if and only if both factors are isolated.
\end{lemma}
\begin{proof}
Projection of chains gives one inclusion. For the other, pad the shorter of two chains by stationary steps at its pure starting point and pair the steps. Products of isolating neighborhoods give sufficiency for isolation. Conversely, any neighborhood of the product contains a product of neighborhoods by compactness. An extra full orbit in either factor neighborhood could be paired with a full orbit in the other invariant set, contradicting isolation of the product.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{central}]
\emph{One game per block.}
For~$P\in\PP$ start with the game of Proposition~\ref{merge:many} with~$r=|P|$. If~$P\notin\II$, take its independent product with the game of Theorem~\ref{fixed:counter}. Denote the resulting game by~$G_P$, its mixed space by~$X_P$ and its unique sink chain component by~$A_P$. Indeed, the preference graph of the product is the directed Cartesian product, whose sink equilibria are the products of the sink equilibria of the factors. Lemma~\ref{prod} gives the same reachable set for all their representatives, with exactly the required isolation property. In a nonisolated block, hold a sink vertex fixed in the merger game and take the disjoint periodic orbits in the other factor.

\emph{Selecting a block.}
Choose~$d\ge1$ with~$2^{d-1}\ge|\PP|$. Assign distinct even-parity words~$c_P\in\{0,1\}^d$ to the blocks and let~$Q$ be their set. Add~$d$ binary players, called selectors, all with the same pure payoff
\begin{equation*}
 f(c)=-\min_{v\in Q}d_{\rm Ham}(c,v)\,,
\end{equation*}
where~$d_{\rm Ham}$ counts differing bits. Keep all players of all the~$G_P$. At the selector word~$c_P$ only the players of~$G_P$ receive their original payoffs. All other players apart from the selectors receive zero. At a word outside~$Q$ all nonselectors receive zero.

Distances from a word to the words of~$Q$ have the same parity. Their minimum changes by at most one along an edge of the cube and changes parity, hence changes by exactly one. Changing a bit at~$c_P$ lowers the payoff. Outside~$Q$, moving toward a nearest word raises it. Selector moves along preference edges therefore strictly increase~$f$, while all other moves preserve it. Every sink equilibrium lies over some~$c_P$. There the inactive blocks have bidirectional edges for every unilateral change, so each sink equilibrium of~$G_P$ gives exactly one sink equilibrium of the whole game.

\emph{Chains near a selected word.}
Put~$X_{-P}=\prod_{P'\ne P}X_{P'}$, with an empty product interpreted as a point. For a vertex~$h$ of a sink equilibrium over~$c_P$, we claim that
\begin{equation}\label{switch}
 D(h)=\{c_P\}\times A_P\times X_{-P}\,.
\end{equation}
With the selectors fixed at~$c_P$ the inactive blocks have the identity flow. Subdividing a line segment in~$X_{-P}$ gives arbitrarily fine chains to any point of that space. Pair them with chains in~$G_P$ as in Lemma~\ref{prod}. This proves inclusion of the right side.

For the opposite inclusion let~$w_l$ be selector~$l$'s probability of the wrong bit and put~$d_0=\max_l w_l$. For~$d_0\le\rho_0$ with~$0<\rho_0<1/2$ sufficiently small, the payoff advantage of each correct bit is at least~$1/2$, uniformly in the nonselectors. Thus~$\dot w_l\le-w_l/4$. The box is forward invariant and~$d_0(Fx)\le\lambda d_0(x)$ there, with~$\lambda=e^{-1/4}$. An $\varepsilon$-chain from~$h$ with~$\varepsilon<(1-\lambda)\rho_0$ therefore satisfies~$d_0\le\varepsilon/(1-\lambda)$ at every step.

Compare each chain point with the point obtained by setting its selectors to~$c_P$. At the latter point the active coordinate of~$F$ is exactly the time-one map of~$G_P$. If~$L_F$ is a Lipschitz bound for~$F$ on the compact space, the projected chain in~$X_P$ has one-step errors bounded by
\begin{equation*}
 \left(1+\frac{L_F}{1-\lambda}\right)\varepsilon\,,
\end{equation*}
independently of the number of steps. Letting~$\varepsilon\to0$ proves~\eqref{switch}.

\emph{Isolation and payoffs.}
Any full integer orbit staying in the selector box has~$d_0=0$, by iterating the contraction from arbitrarily far in the past. Hence an isolating neighborhood for~$A_P$, multiplied by the selector box and~$X_{-P}$, isolates~\eqref{switch}. In a nonisolated block the external periodic orbits persist on the selected slice with all inactive coordinates fixed. Thus isolation holds precisely for the prescribed blocks. Formula~\eqref{switch} makes each class maximal and separates different blocks. Theorem~\ref{gen:main} and Corollary~\ref{terminal} give the minimal attractors and stability.

Finally multiply all payoffs by one common positive denominator. This preserves the graph and rescales time by a positive constant. It preserves~\eqref{uniform}, hence the reachable sets of pure profiles by~\eqref{id:intersection} and their isolation by~\eqref{isoiff}. The periodic orbits are unchanged as sets.
\end{proof}

\begin{example}
To merge five sink equilibria into blocks of three and two, with only the second block isolated, take the nine-player merger game times the game of Theorem~\ref{fixed:counter} for the first block. Use the five-player merger game alone for the second. Two selectors with words~$00$ and~$11$ suffice. The resulting flow has two sink chain components and one minimal attractor. None of the first three sink equilibria belongs to any minimal attractor.
\end{example}

\section{Finite graphs for rational games}\label{sec:graphs}

The realization theorem starts from a partition. Given a payoff table instead, we can approximate the sets that determine mergers and isolation. The approximations need no prior knowledge of an isolating neighborhood. Collins~\cite[Theorems~4.4 and~4.5]{Collins} gives a trapping-set description and upper semicomputability of compact chain-reachable sets. For grid approximation of the invariant set in an isolating neighborhood see Kalies, Mischaikow and van der Vorst~\cite[Theorem~5.8]{KMV}. Here we give explicit rational error bounds for the time-one map and use the same graphs for both tests.

\subsection{Reachable and invariant sets}

Assume all pure payoffs are rational. For~$\delta_n=2^{-n}$ choose a rational finite~$\delta_n$-net~$P_n$ of~$X$ containing the vertices. For instance, round down the probabilities on each simplex to multiples of~$2^{-n}$ and distribute the missing units to distinct coordinates with positive remainders. We need a rational Lipschitz bound~$M$ for~$F$ and rational values~$F_n(p)$ with~$\|F_n(p)-F(p)\|_\infty\le\delta_n$ for~$p\in P_n$.

Write~$f$ for the polynomial vector field in~\eqref{rd}. Absolute coefficient sums give rational bounds~$V\ge\|f\|_\infty$ and~$L\ge\|Df\|_\infty$ on the unit box, using maximum absolute row sums for the derivative and taking~$L\ge1$. We can take~$M=3^{\lceil L\rceil}$ by Gronwall's inequality. Use~$m$ explicit Euler steps of length~$1/m$, where~$m$ exceeds a bound for all~$|g_{ia}|$ and~$m\ge VM/(2\delta_n)$. Each step preserves nonnegativity and the sum on each simplex by~\eqref{rd}. The one-step truncation error is at most~$LV/(2m^2)$, since~$\|Df\,f\|_\infty\le LV$. The accumulated error is bounded by
\begin{equation*}
 \frac{LV}{2m^2}\sum_{k=0}^{m-1}(1+L/m)^k
 \le\frac{VM}{2m}\le\delta_n\,.
\end{equation*}

On~$P_n$ draw the edges
\begin{equation}\label{netedge}
 p\longrightarrow q\quad\Longleftrightarrow\quad
 \|F_n(p)-q\|_\infty\le(M+3)\delta_n\,.
\end{equation}
Let~$R_n(i)$ consist of the vertices reachable from~$h_i$. For a compact semialgebraic~$U\subseteq X$ defined over the rationals, restrict to the induced graph on vertices within~$\delta_n$ of~$U$. Let~$Q_n(U)$ consist of all vertices on directed paths from a cycle to a cycle in this restricted graph. The cycles may differ, and self-loops count as cycles. A superscript~$+$ denotes the relative closed~$\delta_n$-neighborhood of either vertex set. We take this neighborhood to be empty for the empty set.

\begin{theorem}\label{gen:graph}
For every sink representative~$h_i$ and every such~$U$,
\begin{equation}\label{limits}
 D_i=\bigcap_{n\ge1}R_n^+(i),\qquad
 \Inv_F(U)=\bigcap_{n\ge1}Q_n^+(U)\,.
\end{equation}
For each nonempty target the individual outer approximations converge to it in Hausdorff distance. If~$\Inv_F(U)$ is empty then~$Q_n(U)$ is eventually empty. Chain reachability between pure profiles is co-computably enumerable. The running intersection of the graph reachability relations on the~$s$ sink representatives undergoes at most~$s^2$ strict deletions of ordered pairs.
\end{theorem}
\begin{proof}
Round every point of a~$\delta_n$-chain to the net, retaining pure profiles exactly. The four errors are at most~$M\delta_n$ from rounding the input, $\delta_n$ from computing its image, $\delta_n$ from the original jump and~$\delta_n$ from rounding the next point. Thus each rounded step satisfies~\eqref{netedge}. Conversely, each graph edge has true one-step error at most~$(M+4)\delta_n$. If points of~$R_n^+(i)$ approach a limit along a subsequence with~$n\to\infty$, adjust the last jump of the corresponding paths to land at this limit. The errors tend to zero. A path of length zero can use a stationary step at~$h_i$. This proves the first identity and the corresponding limit-point assertion.

Rounding a full integer orbit in~$U$ produces a bi-infinite walk in the restricted graph. In a finite graph, repetitions in the past and future place every vertex of the walk on a path between cycles. Conversely, one can extend a path between cycles indefinitely by repeating the cycles. Now take a convergent sequence of points from~$Q_n^+(U)$ along an unbounded sequence of levels. Through the corresponding vertices take bi-infinite walks indexed with these vertices at time zero. Compactness and a diagonal subsequence give limits at every integer time. They lie in~$U$ because the distance tolerance tends to zero, and consecutive limits are related by~$F$ because the one-step errors vanish. This proves the second identity. For both sequences, outer inclusion and the limit-point assertion imply the stated Hausdorff convergence by compactness. In the empty case infinitely many nonempty approximations would give a limit point.

For pure profiles~$v,w$, we have~$v\leadsto w$ exactly when~$w$ is reachable from~$v$ at every level. Failure can be detected at a finite level by enumeration. Each ordered pair of representatives can be deleted from the running intersection only once.
\end{proof}

\subsection{Quantifiers in the isolation test}

\begin{corollary}\label{gen:arith}
For rational games, each of the following decision problems belongs to~$\Sigma^0_3$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Given a sink equilibrium~$H_i$, is~$\cont(H_i)$ attracting?
\item Given two sink equilibria, do they lie in a common minimal attractor?
\end{enumerate}
\end{corollary}
\begin{proof}
We give tests of the form~$\exists\,\forall\,\exists$ over integers, encoding positive rationals by pairs of integers. The finite tests use rational arithmetic and the decision procedure for first-order sentences over the reals~\cite[p.~39]{Coste}.

For~\textup{(i)}, write~$Z$ as in~\eqref{content} for~$H_i$. Ask whether there is a positive rational~$r$ such that for every~$k\ge1$ there is an~$n\ge1$ with
\begin{equation}\label{test1}
 \max_{x\in R_n^+(i)\,\cup\,Q_n^+(\{Z\le r\})} Z(x)<2^{-k}\,.
\end{equation}
Both targets contain~$K=\cont(H_i)$. Thus the test forces~$D_i=K=\Inv_F(\{Z\le r\})$. Conversely, if~$K$ attracts, Theorem~\ref{gen:main} gives~$D_i=K$ and isolation. Compactness puts a small positive sublevel set inside an isolating neighborhood. Both sequences then converge to~$K$ by Theorem~\ref{gen:graph}, giving~\eqref{test1}.

For~\textup{(ii)} we need isolation of~$D_i$ without a formula for this set. Use the following finite unions of closed rational boxes intersected with~$X$
\begin{equation*}
 U_m=\{x\in X:\dist(x,R_m(i))\le2\delta_m\}\,.
\end{equation*}
Each contains~$D_i$ in its relative interior, and they converge to~$D_i$ in Hausdorff distance. Isolation is equivalent to
\begin{equation}\label{test2}
 \exists m\ge1\ \ \forall k\ge1\ \ \exists n\ge1\qquad
 Q_n^+(U_m)\subseteq\{x\in X:\dist(x,R_k(i))<2\delta_k\}\,.
\end{equation}
Indeed, if~$D_i$ is isolated, choose~$U_m$ inside an isolating neighborhood. The right side of the inclusion contains~$D_i$ with a margin of at least~$\delta_k$. Convergence for this fixed~$U_m$ gives the required~$n$. Conversely, the inclusion for every~$k$ puts~$\Inv_F(U_m)$ in~$\bigcap_k U_k=D_i$, and invariance gives the reverse inclusion.

It remains to test mutual reachability of the given representatives and maximality of the class of~$i$. The latter requires~$h_i\leadsto h_j$ to imply~$h_j\leadsto h_i$ for each~$j$. These are finite Boolean combinations of uniformly~$\Pi^0_1$ relations. Equivalently, the running intersection in Theorem~\ref{gen:graph} gives a convergent computable sequence of truth values for the combined condition. Its limit is one exactly when all stages after some stage give one, a~$\Sigma^0_2$ condition. Conjoining this with~\eqref{test2} and applying Theorem~\ref{gen:main} proves~\textup{(ii)}.
\end{proof}

The bound on deletions gives no stopping rule for recognizing the last deletion. Corollary~\ref{gen:arith} gives a quantifier bound and makes no assertion about running time.

\paragraph{Exact calculations.}
The script \texttt{anc/exact\_checks.py} uses Python 3.10 or later and only the standard library. It checks the pure graphs in Proposition~\ref{merge:many} for~$1\le r\le4$, every nonempty set of even words in dimensions one through four and one such set of each size in dimensions five through seven. It also verifies the player counts, the bounds on the polarized tests and the rational inequalities in~\eqref{spread} and~\eqref{outward}. It uses the payoff formulas without enumerating the full~$356$-player graph.

\end{document}